\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={On injective von Neumann algebras the dynamical entropy of Connes, Narnhofer and Thirring is an affine function of the state},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{mainproposition}[maintheorem]{Proposition}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\II}{\mathrm{II}}
\newcommand{\eps}{\varepsilon}

\newcommand{\fh}{\mathfrak h}

\title{On injective von Neumann algebras\\ the dynamical entropy of Connes, Narnhofer and Thirring\\ is an affine function of the state}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(\alpha\) be an action of an infinite countable amenable group, for example of \(\ZZ\), on an injective von Neumann algebra \(M\), and let \(h_\varphi(\alpha)\) be its entropy in the sense of Connes, Narnhofer and Thirring for an invariant normal state \(\varphi\). We prove that \(h_\varphi(\alpha)\) is an affine function of \(\varphi\). More precisely, there is an element \(c_\alpha\) of the extended positive part of the centre of the fixed point algebra such that \(h_\varphi(\alpha)=\varphi(c_\alpha)\) for all invariant normal states. So if the fixed point algebra is a factor, then all these states have the same entropy. For nuclear \(C^*\)-algebras it follows that the entropy is affine on the set of all invariant states, and that the equilibrium states for a given self-adjoint element form a face of this set if the supremum that they attain is finite.

For automorphisms of hyperfinite algebras Connes, Narnhofer and Thirring stated in 1987 that the entropy is affine. Their proof uses an upper bound for the entropy of finitely many channels in a sum of two states. We show with states from quantum information theory that this bound needs an additional assumption. Our proof does not use it. It uses the concavity of the entropy and the polar decomposition of a vector in the standard form of \(M\otimes M_2(\CC)\).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

Let \(\theta\) be an automorphism of a von Neumann algebra \(M\), and let \(\varphi\) be a normal state on \(M\) with \(\varphi\circ\theta=\varphi\). Connes, Narnhofer and Thirring \cite{CNT87} defined the entropy \(h_\varphi(\theta)\in[0,\infty]\). For \(M=L^\infty(X,\mu)\) it is the entropy of Kolmogorov and Sinai, and for a trace on a hyperfinite algebra it is the entropy of Connes and St\o rmer \cite{CS75}. How does it depend on the state? In ergodic theory the entropy is an affine function of the invariant measure, and by a theorem of Jacobs \cite{Jac63} the entropy of a measure is the mean value of the entropies of its ergodic components. We prove such a theorem for injective von Neumann algebras.

It is not more difficult to treat actions of other groups. Let \(G\) be an infinite countable amenable group and \(\alpha\) an action of \(G\) on \(M\) by automorphisms. A functional \(\varphi\) on \(M\) is called invariant if \(\varphi\circ\alpha_g=\varphi\) for all \(g\in G\). The entropy \(h_\varphi(\alpha)\) is defined in Section~\ref{sec:actions}. For \(G=\ZZ\) and \(\alpha_n=\theta^n\) it is \(h_\varphi(\theta)\). Let \(M^\alpha\) be the algebra of the fixed points. The \emph{extended positive part} of a von Neumann algebra \(N\) is the set of all functions \(c\colon N_*^+\to[0,\infty]\) that are additive, homogeneous and lower semicontinuous for the norm. For instance every positive self-adjoint operator that is affiliated with \(N\) defines such a function. We write \(\varphi(c)\) for \(c(\varphi)\), and for a functional \(\varphi\) on a larger algebra we write \(\varphi(c)\) for \(c(\varphi|_N)\).

\begin{maintheorem}\label{thm:A}
Let \(\alpha\) be an action of an infinite countable amenable group \(G\) on an injective von Neumann algebra \(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For invariant normal states \(\varphi_1\) and \(\varphi_2\) and \(0\le\lambda\le1\)
\[
h_{\lambda\varphi_1+(1-\lambda)\varphi_2}(\alpha)=\lambda\,h_{\varphi_1}(\alpha)+(1-\lambda)\,h_{\varphi_2}(\alpha).
\]
\item There is an element \(c_\alpha\) of the extended positive part of the centre of \(M^\alpha\) such that \(h_\varphi(\alpha)=\varphi(c_\alpha)\) for all invariant normal states \(\varphi\).
\item If \(M^\alpha\) is a factor, then all invariant normal states have the same entropy.
\end{enumerate}
\end{maintheorem}

We call \(c_\alpha\) the entropy operator of \(\alpha\). It need not be a number if \(M\) is a factor: Example~\ref{ex:operator} is an automorphism of the hyperfinite factor \(R\) of type \(\II_1\) with \(c_\theta=s_1p+s_2(1-p)\), where \(p\) is a projection of trace \(\frac12\) and \(s_1\ne s_2\).

For an action of \(G\) on a \(C^*\)-algebra \(A\) with unit and an invariant state \(\varphi\) on \(A\) let \(h_\varphi(\alpha)\) be the entropy of the extension of \(\alpha\) to \(\pi_\varphi(A)''\) for the normal extension of \(\varphi\). If \(A\) is nuclear and \(G=\ZZ\), one gets the same number if one uses only channels into \(A\) \cite[Theorem~VII.2]{CNT87}. An \emph{equilibrium state} for a self-adjoint element \(x\in A\) is an invariant state for which \(h_\varphi(\alpha)-\varphi(x)\) attains its supremum over all invariant states \cite[Section~11]{Sto02}. For a class of asymptotically abelian automorphisms with finite topological entropy Neshveyev and St\o rmer showed that for \(x\) in a certain dense subalgebra the equilibrium states are KMS states for a dynamics that belongs to \(x\) \cite[Theorem~4.1]{NS00}.

\begin{maincorollary}\label{cor:B}
Let \(\alpha\) be an action of an infinite countable amenable group on a nuclear \(C^*\)-algebra \(A\) with unit.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function \(\varphi\mapsto h_\varphi(\alpha)\) is affine on the convex set of all invariant states of \(A\).
\item If \(x\in A\) is self-adjoint and the supremum of \(h_\varphi(\alpha)-\varphi(x)\) is finite, then the equilibrium states for \(x\) form a face of the set of all invariant states. So every extreme point of the set of equilibrium states is an extreme point of the set of all invariant states.
\end{enumerate}
\end{maincorollary}

\subsection{What was known}

For \(G=\ZZ\) the inequality \(\ge\) in part (a) of the theorem, the concavity of the entropy, is due to Connes, Narnhofer and Thirring. For hyperfinite von Neumann algebras and for nuclear \(C^*\)-algebras they also state the equality \cite[VII.5~iii)]{CNT87}. Their proof rests on an upper bound for the entropy \(H_\varphi(\gamma_1,\dots,\gamma_n)\) of finitely many channels, which is defined in Section~\ref{sec:channels}. It is the second half of \cite[Proposition~III.6~e)]{CNT87}:
\begin{equation}\label{e:cntbound}
H_{\lambda\varphi_1+(1-\lambda)\varphi_2}(\gamma_1,\dots,\gamma_n)\le\lambda\,H_{\varphi_1}(\gamma_1,\dots,\gamma_n)+(1-\lambda)\,H_{\varphi_2}(\gamma_1,\dots,\gamma_n)+h(\lambda)
\end{equation}
with \(h(\lambda)=-\lambda\log\lambda-(1-\lambda)\log(1-\lambda)\). For the proof one decomposes \(\varphi=\lambda\varphi_1+(1-\lambda)\varphi_2\) with positive operators \(y\) in the commutant of \(\pi_\varphi(M)\), and one uses the same operators for \(\varphi_1\) and \(\varphi_2\). This is possible if they commute with the derivatives of \(\varphi_1\) and \(\varphi_2\) with respect to \(\varphi\). So \eqref{e:cntbound} is true if \(\varphi_1\) and \(\varphi_2\) are disjoint, because then the derivatives are central. For arbitrary states an assumption of this kind is needed:

\begin{mainproposition}\label{prop:C}
For every \(d\ge2\) there are states \(\varphi_+\) and \(\varphi_-\) on \(M_{2d}(\CC)\otimes M_{2d}(\CC)\) such that for the inclusion \(\gamma\) of the first factor
\[
H_{\frac12\varphi_++\frac12\varphi_-}(\gamma)=\tfrac12H_{\varphi_+}(\gamma)+\tfrac12H_{\varphi_-}(\gamma)+\log2+\tfrac12\log d .
\]
\end{mainproposition}

For \(M=B(K)\otimes B(K)\) and the inclusion \(\gamma\) of the first factor the number \(S(\varphi\circ\gamma)-H_\varphi(\gamma)\) is the entanglement of formation of \(\varphi\), as Benatti and Narnhofer \cite{BN01} noted. The states come from quantum information theory. DiVincenzo, Horodecki, Leung, Smolin and Terhal \cite{DHLST04} found that one bit can unlock an arbitrarily large amount of classical correlation. K.~Horodecki, M.~Horodecki, P.~Horodecki and Oppenheim \cite{HHHO05} carried this over to entanglement: they introduced \(\varphi_+\) and showed that the measurement of one qubit, which turns \(\varphi_+\) into \(\frac12\varphi_++\frac12\varphi_-\), can lower the entanglement of formation from an arbitrarily large value to \(0\). Its value \(\log2+\frac12\log d\) for \(\varphi_+\) is given in \cite[Section~III]{CW05}. For a fixed channel \(\gamma\) into a hyperfinite algebra the left side of \eqref{e:cntbound} can even be larger than the right side by an amount proportional to \(n\), for the channels \(\gamma,\theta\circ\gamma,\dots,\theta^{n-1}\circ\gamma\) of an automorphism \(\theta\) (Example~\ref{ex:linear}). By Theorem~\ref{thm:A} the supremum over all channels is affine nevertheless.

In \cite{CNT87} the upper bound is used only for the equality, which is true by Theorem~\ref{thm:A}. The equality was used later by Moriya \cite[p.~41]{Mor98} for the mean value of the translates of a product state; there the concavity is enough, as Araki and Moriya remark \cite[Section~13.2]{AM03}. Neshveyev and St\o rmer \cite[Lemma~3~(ii)]{NS01} used it for direct sums of algebras, where \eqref{e:cntbound} holds. St\o rmer's survey \cite[p.~163]{Sto02} lists only the concavity. Mohari \cite[p.~34]{Moh17}, who studies the shift of a quantum spin chain, remarks that there is still no proof of the equality. For this shift it would follow from his Theorem~6.12, which says that the dynamical entropy is the mean entropy and which we have not checked. We know no other proof of the equality, and we have found parts (b) and (c) of the theorem nowhere in the literature. We could not read the monograph \cite{NS06}, whose Section~3.2 is on the entropy of dynamical systems; we have seen only its table of contents.

\subsection{The idea of the proof}

Let \(\varphi=\varphi_1+\varphi_2\) with invariant positive normal functionals. On the diagonal of \(M\otimes M_2(\CC)\) we have the functional \(\varphi_1\oplus\varphi_2\). Its entropy for the action \(\alpha_g\otimes\id\) is at most \(h_{\varphi_1}(\alpha)+h_{\varphi_2}(\alpha)\). For \(G=\ZZ\) this follows from a theorem of Neshveyev and St\o rmer on invariant subalgebras of finite index \cite[Corollary~2 and Lemma~3]{NS01}, and we use the same argument: if one restricts a channel to the diagonal, one loses at most \(\log2\), and one can arrange that such a loss occurs only rarely, because for an injective algebra one can put many channels \(\alpha_g\circ\gamma\) together into one. So we have to compare \(\varphi_1\oplus\varphi_2\) with \(\varphi\oplus0\).

Let \(\xi_1\) and \(\xi_2\) be the vectors of \(\varphi_1\) and \(\varphi_2\) in the natural cone of \(L^2(M)\). The functional \(\chi(x)=\sum_{s,t}\langle x_{st}\xi_t,\xi_s\rangle\) on \(M\otimes M_2(\CC)\) has \(\varphi_1\) and \(\varphi_2\) on its diagonal. It belongs to the column with the entries \(\xi_1\) and \(\xi_2\), and \(\varphi\oplus0\) belongs to the row with these entries. The polar decomposition of the row gives a partial isometry that carries \(\chi\) to \(\varphi\oplus0\), and it is fixed by the action. So \(\chi\) and \(\varphi\oplus0\) have the same entropy. But \(\varphi_1\oplus\varphi_2\) is the mean value of \(\chi\) and its image under the inner automorphism that belongs to \(\operatorname{diag}(1,-1)\). Since the entropy is concave, it does not become smaller if we go from \(\chi\) to \(\varphi_1\oplus\varphi_2\). This proves the inequality \(\le\).

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. No human has checked it.

\section{Finitely many channels}\label{sec:channels}

Let \(\eta(t)=-t\log t\) for \(t>0\), \(\eta(0)=0\) and \(h(\lambda)=\eta(\lambda)+\eta(1-\lambda)\). Let \(A\) be a \(C^*\)-algebra of finite dimension, and let \(\Tr\) be the trace on \(A\) with the value \(1\) at the minimal projections. A positive functional \(\omega\) on \(A\) has a density \(h_\omega\in A\) with \(\omega(a)=\Tr(h_\omega a)\). Its entropy is \(S(\omega)=\Tr\eta(h_\omega)\). For \(\omega\le c\varrho\) let \(S(\omega,\varrho)=\Tr h_\omega(\log h_\omega-\log h_\varrho)\) be the relative entropy. We use that it does not increase if one composes both functionals with a unital completely positive map, that it is jointly convex and homogeneous, and so subadditive in the pair \((\omega,\varrho)\), and that \(S(\omega,\varrho)\ge\omega(1)\log\frac{\omega(1)}{\varrho(1)}\). If \(\omega=\sum_j\omega_j\) with positive functionals \(\omega_j\), then
\begin{equation}\label{e:chain}
\sum_jS(\omega_j,\varrho)=\sum_jS(\omega_j,\omega)+S(\omega,\varrho),\qquad\sum_jS(\omega_j,\omega)=S(\omega)-\sum_jS(\omega_j).
\end{equation}

Let \(M\) be a \(C^*\)-algebra with unit. A \emph{channel} into \(M\) is a unital completely positive map \(\gamma\colon A\to M\) with a finite-dimensional domain \(A\). Let \(\varphi\ne0\) be a positive functional on \(M\) and \(\gamma_k\colon A_k\to M\), \(1\le k\le n\), channels. A \emph{decomposition} of \(\varphi\) is a family of positive functionals \(\varphi_i\) with \(\sum_i\varphi_i=\varphi\), where \(i=(i_1,\dots,i_n)\) runs through a product \(I_1\times\dots\times I_n\) of finite sets. For \(j\in I_k\) let \(\varphi^k_j\) be the sum of the \(\varphi_i\) with \(i_k=j\). The \emph{value} of the decomposition is
\begin{equation}\label{e:value}
V=\sum_i\eta(\varphi_i(1))+\sum_{k=1}^n\sum_{j\in I_k}S(\varphi^k_j\circ\gamma_k,\varphi\circ\gamma_k),
\end{equation}
and \(H_\varphi(\gamma_1,\dots,\gamma_n)\) is the supremum of the values of all decompositions. This is the definition of Connes, Narnhofer and Thirring in the form that they give in \cite[Remarks~III.5, 3]{CNT87}. If \(M\) is a von Neumann algebra and \(\varphi\) is normal, then the \(\varphi_i\) are normal. If \(\bar\varphi\) is the normal extension of \(\varphi\) to \(\pi_\varphi(M)''\), then the decompositions of \(\varphi\) and of \(\bar\varphi\) correspond to each other, and so \(H_\varphi(\gamma_1,\dots,\gamma_n)=H_{\bar\varphi}(\pi_\varphi\circ\gamma_1,\dots,\pi_\varphi\circ\gamma_n)\).

Let \(\varphi\) be a state, and let \(p_i=\varphi_i(1)\) and \(p_j^k=\varphi_j^k(1)\). For a positive functional \(\omega\ne0\) on a finite-dimensional algebra let \(s(\omega)=\omega(1)S(\omega/\omega(1))\), and \(s(0)=0\). Since \(S(\omega)=s(\omega)+\eta(\omega(1))\), we get from \eqref{e:chain}
\begin{equation}\label{e:value2}
V=-I+\sum_{k=1}^n\chi_k,\quad I=\sum_{k,j}\eta(p_j^k)-\sum_i\eta(p_i),\quad\chi_k=s(\varphi\circ\gamma_k)-\sum_js(\varphi_j^k\circ\gamma_k).
\end{equation}
Here \(I\) is the relative entropy of the probability distribution \((p_i)\) and the product of its marginal distributions. So \(I\ge0\), and \(I\) does not increase if one puts together elements of the sets \(I_k\).

We collect the properties that we need. For \(c>0\) and a state \(\varphi\)
\begin{equation}\label{e:scale}
H_{c\varphi}(\gamma_1,\dots,\gamma_n)=c\,H_\varphi(\gamma_1,\dots,\gamma_n)+\eta(c).
\end{equation}

\begin{lemma}[Connes, Narnhofer, Thirring]\label{l:rules}
Let \(\varphi\) be a state on \(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\beta_k\) are unital completely positive maps of finite-dimensional algebras into \(A_k\), then \(H_\varphi(\gamma_1\circ\beta_1,\dots,\gamma_n\circ\beta_n)\le H_\varphi(\gamma_1,\dots,\gamma_n)\).
\item If \(T\colon M_0\to M\) is a unital completely positive map of another algebra and the \(\gamma_k\) are channels into \(M_0\), then \(H_\varphi(T\circ\gamma_1,\dots,T\circ\gamma_n)\le H_{\varphi\circ T}(\gamma_1,\dots,\gamma_n)\). If \(T\) is an isomorphism, there is equality.
\item \(H_\varphi(\gamma_1,\dots,\gamma_n)\) depends only on the set \(\{\gamma_1,\dots,\gamma_n\}\). For finite sets \(X\) and \(Y\) of channels \(H_\varphi(X)\le H_\varphi(X\cup Y)\le H_\varphi(X)+H_\varphi(Y)\). Moreover \(0\le H_\varphi(\gamma)\le S(\varphi\circ\gamma)\).
\item Let \(\varphi=\varphi_1+\varphi_2\) with positive functionals \(\varphi_1,\varphi_2\ne0\). Then
\[
H_\varphi(\gamma_1,\dots,\gamma_n)\ge H_{\varphi_1}(\gamma_1,\dots,\gamma_n)+H_{\varphi_2}(\gamma_1,\dots,\gamma_n)-n\,h(\varphi_1(1)).
\]
\item If in \textup{(d)} \(\varphi_1=\varphi(z\,\cdot\,)\) with a projection \(z\) in the centre of \(M\), then
\[
H_\varphi(\gamma_1,\dots,\gamma_n)\le H_{\varphi_1}(\gamma_1,\dots,\gamma_n)+H_{\varphi_2}(\gamma_1,\dots,\gamma_n).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) to (d) are in \cite[Proposition~III.6]{CNT87}. We recall the proof of (d). Decompositions of \(\varphi_1\) and \(\varphi_2\) with the index sets \(I_k\) and \(I'_k\) and the values \(V_1\) and \(V_2\) form together a decomposition of \(\varphi\) with the index sets \(I_k\sqcup I'_k\), if one puts \(0\) for the other indices. By \eqref{e:chain} its value is \(V_1+V_2+\sum_k\bigl(S(\varphi_1\circ\gamma_k,\varphi\circ\gamma_k)+S(\varphi_2\circ\gamma_k,\varphi\circ\gamma_k)\bigr)\), and each term of the sum is at least \(-h(\varphi_1(1))\).

(e) Let \((\varphi_i)\) be a decomposition of \(\varphi\). The functionals \(\varphi_i(z\,\cdot\,)\) and \(\varphi_i((1-z)\,\cdot\,)\) form decompositions of \(\varphi_1\) and \(\varphi_2\). The value of \((\varphi_i)\) is at most the sum of the two values, because \(\eta(s+t)\le\eta(s)+\eta(t)\) and because the relative entropy is subadditive.
\end{proof}

The next lemma says that \(H_\varphi(\gamma_1,\dots,\gamma_n)\) is continuous in the channels and in the state, with bounds proportional to \(n\). Part (a) is a version of \cite[Theorem~VI.3]{CNT87}; with \eqref{e:value2} the proof is short. Let \(e_{st}\) be the matrix units of \(M_d(\CC)\) and \(\|x\|_\varphi=\varphi(x^*x)^{1/2}\).

\begin{lemma}\label{l:continuous}
For every \(d\ge1\) and \(\eps>0\) there are numbers \(b,\delta>0\) with the following properties. Let \(\varphi\) be a state on \(M\) and let \(\gamma_k\colon M_d(\CC)\to M\), \(1\le k\le n\), be channels.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\gamma'_k\colon M_d(\CC)\to M\) are channels too, then
\[
|H_\varphi(\gamma_1,\dots,\gamma_n)-H_\varphi(\gamma'_1,\dots,\gamma'_n)|\le\sum_{k=1}^n\Bigl(\eps+b\sum_{s,t}\|\gamma_k(e_{st})-\gamma'_k(e_{st})\|_\varphi\Bigr).
\]
\item If \(\varphi'\) is a state on \(M\) with \(\|\varphi-\varphi'\|\le\delta\), then \(|H_\varphi(\gamma_1,\dots,\gamma_n)-H_{\varphi'}(\gamma_1,\dots,\gamma_n)|\le n\eps\).
\end{enumerate}
\end{lemma}

\begin{proof}
The function \(s\) is continuous on the compact set of the positive functionals \(\omega\) on \(M_d(\CC)\) with \(\omega(1)\le1\), and it is homogeneous. So for every \(\eps'>0\) there is a number \(b'\) with
\begin{equation}\label{e:s}
|s(\omega)-s(\omega')|\le\eps'\max(\omega(1),\omega'(1))+b'\|\omega-\omega'\|
\end{equation}
for all positive functionals \(\omega\) and \(\omega'\) on \(M_d(\CC)\).

(a) Let \((\varphi_i)\) be a decomposition of \(\varphi\) and \(y_{st}=\gamma_k(e_{st})-\gamma'_k(e_{st})\). By the inequality of Cauchy and Schwarz, used twice,
\[
\sum_j\|\varphi_j^k\circ(\gamma_k-\gamma_k')\|\le\sum_{s,t,j}|\varphi_j^k(y_{st})|\le\sum_{s,t,j}\varphi_j^k(1)^{\frac12}\varphi_j^k(y_{st}^*y_{st})^{\frac12}\le\sum_{s,t}\|y_{st}\|_\varphi .
\]
In \eqref{e:value2} the number \(I\) does not depend on the channels, and by \eqref{e:s} the two numbers \(\chi_k\) differ by at most \(2\eps'+2b'\sum_{s,t}\|y_{st}\|_\varphi\).

(b) We replace \(M\) by \(M^{**}\) and assume that \(M\) is a von Neumann algebra in standard form and that the states are normal. First we make the index sets small. We divide the state space of \(M_d(\CC)\) into sets \(U_1,\dots,U_r\) that are so small that \(|S(\omega)-S(\omega')|\le\eps'\) for \(\omega\) and \(\omega'\) in the convex hull of one of them. Let \((\varphi_i)\) be a decomposition of \(\varphi\). For \(j\in I_k\) let \(u\) be the number with \(\varphi_j^k\circ\gamma_k/\varphi_j^k(1)\in U_u\). We add all \(\varphi_i\) that belong to the same numbers \((u_1,\dots,u_n)\). This gives a decomposition with the index sets \(\{1,\dots,r\}\). The number \(I\) does not increase, and \(\sum_js(\varphi_j^k\circ\gamma_k)\) changes by at most \(\eps'\). So the value decreases by at most \(n\eps'\). This reduction is in \cite[Lemma~VI.1]{CNT87}.

Now let \((\varphi_i)\) be a decomposition of \(\varphi\) with the index sets \(\{1,\dots,r\}\). Let \(\xi\) and \(\xi'\) be the vectors of \(\varphi\) and \(\varphi'\) in the natural cone. Then \(t=\|\xi-\xi'\|\le\|\varphi-\varphi'\|^{1/2}\) \cite[Lemma~2.10]{Haa75}. There are positive operators \(y_i\in M'\) with \(\varphi_i(x)=\langle xy_i\xi,\xi\rangle\) and \(\sum_iy_i=1\). The functionals \(\varphi'_i(x)=\langle xy_i\xi',\xi'\rangle\) form a decomposition of \(\varphi'\), and
\[
\sum_i\|\varphi_i-\varphi'_i\|\le\sum_i\|y_i^{1/2}(\xi-\xi')\|\bigl(\|y_i^{1/2}\xi\|+\|y_i^{1/2}\xi'\|\bigr)\le2t .
\]
If two probability distributions \(p\) and \(p'\) on a set with \(R\) elements satisfy \(\sum_i|p_i-p_i'|=2u\), then \(p=(1-u)q+ua\) and \(p'=(1-u)q+ua'\) with probability distributions \(q\), \(a\) and \(a'\), and since the entropy of a mixture lies between the mean value of the entropies and this mean value plus \(h(u)\), the entropies of \(p\) and \(p'\) differ by at most \(u\log R+h(u)\). For the distributions of all \(i\) we have \(R=r^n\) and \(u\le t\), for the marginal distributions \(R=r\). So for \(t\le\frac12\) the two numbers \(I\) differ by at most \(2n(t\log r+h(t))\). By \eqref{e:s} each \(\chi_k\) changes by at most \(3\eps'+4b't\). So if \(\|\varphi-\varphi'\|\) is smaller than a number that depends only on \(d\) and \(\eps'\), then \(H_\varphi(\gamma_1,\dots,\gamma_n)\le H_{\varphi'}(\gamma_1,\dots,\gamma_n)+5n\eps'\). We can exchange \(\varphi\) and \(\varphi'\).
\end{proof}

\section{Proof of Proposition~\ref{prop:C}}\label{sec:locking}

Let \((e_i)\) and \((f_i)\) be orthonormal bases of \(\CC^d\) with \(|\langle e_i,f_j\rangle|^2=\frac1d\) for all \(i\) and \(j\), for example the standard basis and its Fourier transform. Let \(K=\CC^d\otimes\CC^2\) with the standard basis \(e_{ij}\), \(1\le i\le d\), \(j=0,1\), and \(M=B(K)\otimes B(K)\). For \(c\in\CC^d\) let
\[
\psi_c^\pm=\frac1{\sqrt2}\Bigl(\sum_i\langle c,e_i\rangle\,e_{i0}\otimes e_{i0}\pm\sum_i\langle c,f_i\rangle\,e_{i1}\otimes e_{i1}\Bigr),\qquad\varphi_\pm(x)=\frac1d\sum_c\langle x\psi_c^\pm,\psi_c^\pm\rangle,
\]
where the sum is over the vectors \(c\) of an orthonormal basis. The maps \(c\mapsto\psi_c^\pm\) are linear and isometric, and the states \(\varphi_\pm\) do not depend on the basis.

\emph{The state \(\varphi=\frac12(\varphi_++\varphi_-)\).} The terms that contain both \(j=0\) and \(j=1\) cancel. If we use the basis \((e_i)\) for the terms with \(j=0\) and the basis \((f_i)\) for those with \(j=1\), we get
\[
\varphi(x)=\frac1{2d}\sum_{i,j}\langle x(e_{ij}\otimes e_{ij}),e_{ij}\otimes e_{ij}\rangle .
\]
On \(B(K)\otimes1\) the states \(\varphi_+\), \(\varphi_-\) and \(\varphi\) are the normalized trace with the entropy \(\log2d\). In the decomposition of \(\varphi\) into the \(2d\) functionals above, every piece is a multiple of a pure state on \(B(K)\otimes1\). For one channel \(I=0\) in \eqref{e:value2}. So \(H_\varphi(\gamma)=\log2d\).

\emph{The states \(\varphi_\pm\).} Every functional \(\varphi_i\le\varphi_+\) is a sum of functionals that belong to vectors \(\psi_c^+\). For a unit vector \(c\) the density of the state of \(\psi_c^+\) on \(B(K)\otimes1\) is diagonal with the eigenvalues \(\frac12|\langle c,e_i\rangle|^2\) and \(\frac12|\langle c,f_i\rangle|^2\). Its entropy is
\[
\log2+\tfrac12\bigl(H_e(c)+H_f(c)\bigr),\qquad H_e(c)=\sum_i\eta(|\langle c,e_i\rangle|^2),\quad H_f(c)=\sum_i\eta(|\langle c,f_i\rangle|^2).
\]
By the uncertainty relation of Maassen and Uffink \cite{MU88} \(H_e(c)+H_f(c)\ge\log d\). Since the entropy is concave, \(\chi\le\log2d-\log2-\frac12\log d=\frac12\log d\) for every decomposition of \(\varphi_+\) in \eqref{e:value2}. For the decomposition that belongs to the basis \(c=e_1,\dots,e_d\) we have \(H_e(c)=0\) and \(H_f(c)=\log d\), and so there is equality. Hence \(H_{\varphi_+}(\gamma)=\frac12\log d\), and in the same way \(H_{\varphi_-}(\gamma)=\frac12\log d\). This proves the proposition, because \(\log2d=\frac12\log d+\log2+\frac12\log d\).\qed

\begin{example}\label{ex:linear}
The left side of \eqref{e:cntbound} can also be larger than the right side by an amount proportional to \(n\), for the channels \(\gamma,\theta\circ\gamma,\dots,\theta^{n-1}\circ\gamma\) of an automorphism \(\theta\). Let \(N\) be the tensor product of copies of \(M_2(\CC)\) for all \(k\in\ZZ\) with respect to the normalized traces \(\tr\), let \(\tau\) be its trace and \(\theta_0\) the shift, and for \(a\in M_2(\CC)\) let \(a_k\in N\) be the element \(a\) at the place \(k\). Let \(M=N\otimes M_4(\CC)\), \(\theta=\theta_0\otimes\id\) and
\[
\gamma\colon M_2(\CC)\to M,\qquad\gamma(a)=\sum_{j=0}^3(\sigma_ja\sigma_j)_0\otimes e_{jj},
\]
where \(\sigma_0=1\) and \(\sigma_1,\sigma_2,\sigma_3\) are the Pauli matrices. Then \(\frac14\sum_j\sigma_ja\sigma_j=\tr(a)1\). Let \(f=\frac12(1,1,1,1)\in\CC^4\), \(\varphi_1=\tau\otimes\langle\,\cdot\,f,f\rangle\) and \(\varphi=\tau\otimes\tr=\frac14\varphi_1+\frac34\varphi_2\).

Every positive functional \(\psi\le\varphi_1\) has the form \(\psi_0\otimes\langle\,\cdot\,f,f\rangle\), and so \(\psi(\theta^k(\gamma(a)))=\psi(1)\tr(a)\). Hence all \(\chi_k\) in \eqref{e:value2} are \(0\), and \(H_{\varphi_1}(\gamma,\dots,\theta^{n-1}\circ\gamma)=0\). Now let \(q_0\) and \(q_1\) be the diagonal projections of rank \(1\) in \(M_2(\CC)\). The functionals
\[
\omega_i(x)=\frac14\sum_{j=0}^3\tau\Bigl(\,\prod_{k=0}^{n-1}(\sigma_jq_{i_k}\sigma_j)_k\;x_{jj}\Bigr),\qquad i=(i_0,\dots,i_{n-1})\in\{0,1\}^n,
\]
form a decomposition of \(\varphi\) with \(\omega_i(1)=2^{-n}\), and the sum of the \(\omega_i\) with \(i_k=s\) has the value \(\tr(q_sa)\) at \(\theta^k(\gamma(a))\). So \(I=0\) and all \(\chi_k=\log2\), and \(H_\varphi(\gamma,\dots,\theta^{n-1}\circ\gamma)=n\log2\), the largest value that is possible. Since \(H_{\varphi_2}(\gamma,\dots,\theta^{n-1}\circ\gamma)\le n\log2\), the left side of \eqref{e:cntbound} for \(\lambda=\frac14\) is larger than the right side by at least \(\frac n4\log2-h(\frac14)\). But \(\varphi_1\), \(\varphi_2\) and \(\varphi\) have the same entropy by part (c) of Theorem~\ref{thm:A}, because the fixed point algebra of \(\theta\) is the factor \(1\otimes M_4(\CC)\).
\end{example}

\section{The entropy of an action}\label{sec:actions}

In the rest of the paper \(G\) is an infinite countable amenable group and \(\alpha\) is an action of \(G\) on a von Neumann algebra \(M\). A finite set \(F\ne\emptyset\) in \(G\) is \((L,\delta)\)-invariant for a finite set \(L\ni e\) and \(\delta>0\) if \(|FL|\le(1+\delta)|F|\). Such sets exist, since \(G\) is amenable. We write \(\lim_F\) for limits with respect to these pairs \((L,\delta)\): a property holds for all sufficiently invariant \(F\) if there is a pair \((L,\delta)\) such that it holds for all \((L,\delta)\)-invariant sets. For \(G=\ZZ\) one can think of \(F=\{0,1,\dots,n-1\}\) and \(n\to\infty\).

Let \(\varphi\) be an invariant normal state and \(\gamma\) a channel into \(M\). For a finite set \(F\subseteq G\) let \(H_\varphi(\gamma;F)\) be the number \(H_\varphi\) for the set of the channels \(\alpha_g\circ\gamma\), \(g\in F\). By Lemma~\ref{l:rules} (b) and (c) this function of \(F\) is increasing, subadditive and invariant under translations from the left. So by \cite[Theorem~6.1]{LW00}, which rests on the work of Ornstein and Weiss \cite{OW87}, the limit
\[
h_\varphi(\gamma,\alpha)=\lim_F\frac1{|F|}H_\varphi(\gamma;F)
\]
exists. The entropy \(h_\varphi(\alpha)\in[0,\infty]\) is the supremum of these numbers over all channels \(\gamma\) into \(M\). For \(G=\ZZ\) this is the definition in \cite[Section~VII]{CNT87}. For \(G=\ZZ^\nu\) it is due to Hudetz \cite{Hud88}, and for amenable groups and a trace to Kawahigashi \cite[Section~2]{Kaw91}. Every finite-dimensional \(C^*\)-algebra \(A\) is the range of a conditional expectation of a matrix algebra. So by Lemma~\ref{l:rules} (a) we can restrict ourselves to channels whose domain is a matrix algebra. For an invariant positive normal functional \(\varphi\ne0\) we put \(h_\varphi(\alpha)=\varphi(1)h_{\varphi/\varphi(1)}(\alpha)\), and we do the same for \(h_\varphi(\gamma,\alpha)\). By \eqref{e:scale} this is again the limit of \(\frac1{|F|}H_\varphi(\gamma;F)\).

\begin{lemma}\label{l:corner}
Let \(\varphi\) be an invariant normal state.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\kappa\) is an isomorphism of \(M\) onto \(M_1\), then \(h_{\varphi\circ\kappa^{-1}}(\kappa\alpha\kappa^{-1})=h_\varphi(\alpha)\).
\item If \(e\in M^\alpha\) is a projection with \(\varphi(e)=1\), then the restriction of \(\alpha\) to \(eMe\) has the entropy \(h_\varphi(\alpha)\) for the restriction of \(\varphi\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from Lemma~\ref{l:rules} (b). (b) Every positive functional \(\psi\le\varphi\) satisfies \(\psi(x)=\psi(exe)\). So a channel \(\gamma\) into \(M\) gives the same numbers as the channel \(e\gamma(\,\cdot\,)e\) into \(eMe\). Conversely, if \(\gamma_0\) is a channel into \(eMe\) and \(\omega\) is a state on its domain, then \(\gamma=\gamma_0+\omega(\,\cdot\,)(1-e)\) is a channel into \(M\) with \(e\gamma(\,\cdot\,)e=\gamma_0\).
\end{proof}

Many estimates for \(H_\varphi(\gamma_1,\dots,\gamma_n)\) lose a constant for every channel, for example Lemma~\ref{l:rules} (d). The next lemma says that in an injective algebra one can replace the channels \(\alpha_g\circ\gamma\), \(g\in F\), by channels \(\alpha_c\circ\Psi\) with \(c\) in a much smaller set. For \(G=\ZZ\) this is the passage from \(\theta\) to a power \(\theta^N\).

\begin{lemma}\label{l:few}
Let \(M=M_0\otimes B(K)\) with an injective von Neumann algebra \(M_0\) and \(\dim K<\infty\). Let \(\varphi\) be an invariant normal state on \(M\), let \(\gamma_1,\dots,\gamma_m\colon M_d(\CC)\to M\) be channels and \(0<\eps\le1\). There are a channel \(\Psi_0\colon M_r(\CC)\to M_0\) and a finite set \(L\subseteq G\) with the following property. Every finite set \(F\ne\emptyset\) with \(|FL|\le2|F|\) has a subset \(C\) with \(|C|\le\eps|F|\) such that
\[
H_{\varphi'}(\gamma_l;F)\le H_{\varphi'}(\Psi_0\otimes\id_{B(K)};C)+\eps|F|
\]
for all \(l\) and all invariant positive functionals \(\varphi'\le\varphi\) with \(\varphi'(1)\ge\eps\).
\end{lemma}

\begin{proof}
We choose a finite set \(L\) with \(|L|\ge\frac2\eps\). Let \(b\) be the number in Lemma~\ref{l:continuous} for \(d\) and \(\frac\eps2\).

Since \(M_0\) is injective, it is semidiscrete \cite{Con76,Was77}: there are nets of normal unital completely positive maps \(S_i\colon M_0\to M_{n_i}(\CC)\) and of channels \(T_i\colon M_{n_i}(\CC)\to M_0\) with \(T_iS_i\to\id\) \(\sigma\)-weakly at every point. The maps \(T\circ S\) of this kind form a convex set, because \(\lambda T_1S_1+(1-\lambda)T_2S_2=T\circ(S_1\oplus S_2)\) with \(T(y)=\lambda T_1(y_{11})+(1-\lambda)T_2(y_{22})\) for block matrices \(y\). Since a convex set has the same closure for the \(\sigma\)-weak and the \(\sigma\)-strong topology, for finitely many elements \(x\in M\) the numbers \(\|x-(TS\otimes\id)(x)\|_\varphi\) can be made as small as we want. We do this for the elements \(\alpha_k(\gamma_l(e_{st}))\) with \(k\in LL^{-1}\) and get a channel \(\Psi=T\otimes\id\) and unital completely positive maps \(\beta_{l,k}=(S\otimes\id)\circ\alpha_k\circ\gamma_l\) with
\[
b\sum_{s,t}\|\alpha_k(\gamma_l(e_{st}))-\Psi(\beta_{l,k}(e_{st}))\|_\varphi\le\tfrac12\eps^2 .
\]

Let \(F\) be given, and let \(C\subseteq F\) be a maximal set for which the sets \(cL\), \(c\in C\), are mutually disjoint. Then \(|C||L|\le|FL|\le2|F|\), and so \(|C|\le\eps|F|\). For \(g\in F\) the set \(gL\) meets one of the sets \(cL\). So we can write \(g=c(g)k(g)\) with \(c(g)\in C\) and \(k(g)\in LL^{-1}\). Let \(\varphi''=\varphi'/\varphi'(1)\). Then \(\|x\|_{\varphi''}\le\eps^{-1/2}\|x\|_\varphi\) and \(\|\alpha_c(x)\|_{\varphi''}=\|x\|_{\varphi''}\). By Lemma~\ref{l:continuous} (a) and Lemma~\ref{l:rules} (a), (c)
\[
H_{\varphi''}(\gamma_l;F)\le H_{\varphi''}\bigl(\{\alpha_{c(g)}\circ\Psi\circ\beta_{l,k(g)}:g\in F\}\bigr)+\eps|F|\le H_{\varphi''}(\Psi;C)+\eps|F| .
\]
With \eqref{e:scale} we get the inequality for \(\varphi'\).
\end{proof}

\section{Proof of Theorem~\ref{thm:A} and Corollary~\ref{cor:B}}\label{sec:proof}

\subsection{The entropy is affine}

Let \(M\) be injective. We write \(\fh(\varphi)=h_\varphi(\alpha)\) for invariant positive normal functionals \(\varphi\), with \(\fh(0)=0\). This function is homogeneous. We also consider the action \(\alpha_g\otimes\id\) on \(M\otimes M_2(\CC)\), and we write \(\fh_2\) for its entropy. For part (a) of the theorem we have to show that \(\fh(\varphi_1+\varphi_2)=\fh(\varphi_1)+\fh(\varphi_2)\) for invariant functionals \(\varphi_1,\varphi_2\ne0\). Let \(\varphi=\varphi_1+\varphi_2\). We can assume that \(\varphi(1)=1\).

\emph{Step 1: \(\fh(\varphi)\ge\fh(\varphi_1)+\fh(\varphi_2)\).} Let \(\gamma_1\) and \(\gamma_2\) be channels \(M_d(\CC)\to M\), and let \(\eps>0\) be smaller than \(\varphi_1(1)\) and \(\varphi_2(1)\). By Lemma~\ref{l:few} there is a channel \(\Psi\) into \(M\) such that every sufficiently invariant set \(F\) has a subset \(C\) with \(|C|\le\eps|F|\) and \(H_{\varphi_l}(\gamma_l;F)\le H_{\varphi_l}(\Psi;C)+\eps|F|\) for \(l=1,2\). By Lemma~\ref{l:rules} (c) and (d)
\begin{align*}
H_\varphi(\Psi;F)&\ge H_\varphi(\Psi;C)\ge H_{\varphi_1}(\Psi;C)+H_{\varphi_2}(\Psi;C)-|C|\log2\\
&\ge H_{\varphi_1}(\gamma_1;F)+H_{\varphi_2}(\gamma_2;F)-3\eps|F| .
\end{align*}
So \(\fh(\varphi)\ge h_{\varphi_1}(\gamma_1,\alpha)+h_{\varphi_2}(\gamma_2,\alpha)-3\eps\).

\emph{Step 2: For \((\varphi_1\oplus\varphi_2)(x)=\varphi_1(x_{11})+\varphi_2(x_{22})\) on \(M\otimes M_2(\CC)\) we have \(\fh_2(\varphi_1\oplus\varphi_2)\le\fh(\varphi_1)+\fh(\varphi_2)\).} Let \(\psi=\varphi_1\oplus\varphi_2\), let \(\gamma\colon M_d(\CC)\to M\otimes M_2(\CC)\) be a channel and \(0<\eps\le1\). By Lemma~\ref{l:few} there is a channel \(\Psi_0\colon M_r(\CC)\to M\) such that every sufficiently invariant set \(F\) has a subset \(C\) with \(|C|\le\eps|F|\) and \(H_\psi(\gamma;F)\le H_\psi(\Psi_0\otimes\id;C)+\eps|F|\).

Let \(D\subseteq M_2(\CC)\) be the algebra of the diagonal matrices and \(E\) the conditional expectation of \(M_2(\CC)\) onto \(D\) that preserves the trace. Let \(\varrho=\psi\circ(\Psi_0\otimes\id)\), and let \(\sigma\) be a positive functional on \(M_r(\CC)\otimes M_2(\CC)\) that is smaller than a multiple of \(\varrho\). The density of \(\varrho\) belongs to \(M_r(\CC)\otimes D\), and \(h_\sigma\le2(\id\otimes E)(h_\sigma)\). So if \(\sigma'\) and \(\varrho'\) are the restrictions of \(\sigma\) and \(\varrho\) to \(M_r(\CC)\otimes D\), then
\[
S(\sigma,\varrho)-S(\sigma',\varrho')=\Tr h_\sigma\bigl(\log h_\sigma-\log(\id\otimes E)(h_\sigma)\bigr)\le\sigma(1)\log2 .
\]
Since \(\psi\) is invariant, \(\varrho=\psi\circ(\alpha_c\circ\Psi_0\otimes\id)\) for all \(c\). So if we restrict the channels \(\alpha_c\circ\Psi_0\otimes\id\), \(c\in C\), to \(M_r(\CC)\otimes D\), then the value of a decomposition of \(\psi\) decreases by at most \(|C|\log2\). The restricted channels have their values in \(M\otimes D\), which is the direct sum of two copies of \(M\), and \(\psi\) is \(\varphi_1\) on the first and \(\varphi_2\) on the second one. For the functional that is \(\varphi_1\) on the first copy and \(0\) on the second one the restricted channels give the number \(H_{\varphi_1}(\Psi_0;C)\), and similarly for \(\varphi_2\). By Lemma~\ref{l:rules} (b) and (e)
\[
H_\psi(\Psi_0\otimes\id;C)\le H_{\varphi_1}(\Psi_0;C)+H_{\varphi_2}(\Psi_0;C)+|C|\log2 ,
\]
and on the right side we can replace \(C\) by \(F\) in the first two terms. Hence \(h_\psi(\gamma,\alpha\otimes\id)\le\fh(\varphi_1)+\fh(\varphi_2)+2\eps\).

\emph{Step 3: \(\fh(\varphi)\le\fh(\varphi_1)+\fh(\varphi_2)\).} Let \(L^2(M)\) be the standard form of \(M\) with the involution \(J\) and the natural cone \cite{Haa75}. We write \(\xi^*=J\xi\) and \(\xi y=Jy^*J\xi\) for \(\xi\in L^2(M)\) and \(y\in M\), so that \((x\xi y)^*=y^*\xi^*x^*\). The standard form of \(M\otimes M_2(\CC)\) is the space of the \(2\times2\) matrices with entries in \(L^2(M)\), with the multiplication of matrices and the involution \((\xi_{st})^*=(\xi_{ts}^*)\). Let \(\xi_l\) be the vector of \(\varphi_l\) in the cone of \(L^2(M)\). Then \(\xi_l^*=\xi_l\). Let
\[
\zeta=\begin{pmatrix}\xi_1&\xi_2\\0&0\end{pmatrix},\quad\zeta^*=\begin{pmatrix}\xi_1&0\\\xi_2&0\end{pmatrix},\quad\langle x\zeta,\zeta\rangle=\varphi(x_{11}),\quad\chi(x)=\langle x\zeta^*,\zeta^*\rangle=\sum_{s,t}\langle x_{st}\xi_t,\xi_s\rangle .
\]
Vectors in the standard form have a polar decomposition: \(\zeta=u|\zeta|\) with a vector \(|\zeta|\) in the cone and a partial isometry \(u\in M\otimes M_2(\CC)\) such that \(u^*u\) is the projection onto the closure of \((M\otimes M_2(\CC))'|\zeta|\), and the pair \((u,|\zeta|)\) is unique. For \(|\zeta|\) is the vector in the cone that defines the same functional on the commutant as \(\zeta\), and \(u\) is the operator \(x'|\zeta|\mapsto x'\zeta\). Now \(\zeta^*=|\zeta|u^*\) and \(|\zeta|u^*u=|\zeta|\). Therefore
\[
\chi(x)=\langle x|\zeta|u^*,|\zeta|u^*\rangle=\langle x|\zeta|,|\zeta|\rangle,\qquad\varphi(x_{11})=\langle x\zeta,\zeta\rangle=\chi(u^*xu).
\]
The canonical unitary operators on \(L^2(M\otimes M_2(\CC))\) that implement \(\alpha_g\otimes\id\) act on the entries of a matrix by the canonical unitary operators of \(\alpha_g\), and these fix \(\xi_1\) and \(\xi_2\), because \(\varphi_1\) and \(\varphi_2\) are invariant. So they fix \(\zeta\), and by the uniqueness of the polar decomposition \(u\) is a fixed point of \(\alpha_g\otimes\id\). Hence \(x\mapsto uxu^*\) is an isomorphism of the corner of \(u^*u\) onto the corner of \(uu^*\) that commutes with the action and carries \(\chi\) to the functional \(x\mapsto\varphi(x_{11})\). By Lemma~\ref{l:corner} \(\fh_2(\chi)=\fh(\varphi)\).

The matrix \(w=\operatorname{diag}(1,-1)\) is fixed by \(\alpha_g\otimes\id\), and \(\frac12(\chi+\chi\circ\Ad w)=\varphi_1\oplus\varphi_2\). By Step~1 for the injective algebra \(M\otimes M_2(\CC)\), Lemma~\ref{l:corner} (a) and Step~2
\[
\fh(\varphi)=\fh_2(\chi)=\tfrac12\fh_2(\chi)+\tfrac12\fh_2(\chi\circ\Ad w)\le\fh_2(\varphi_1\oplus\varphi_2)\le\fh(\varphi_1)+\fh(\varphi_2).
\]
This proves part (a) of Theorem~\ref{thm:A}.\qed

\subsection{The entropy operator}

Let \(e\) be the supremum of the supports of all invariant normal states. It belongs to \(M^\alpha\). If \(v\in M^\alpha\) is unitary and \(\varphi\) is invariant, then \(\varphi\circ\Ad v\) is invariant. So \(e\) is in the centre of \(M^\alpha\). Let \(N=M^\alpha e\) be the fixed point algebra of \(eMe\). By a theorem of Kov\'acs and Sz\H ucs \cite[Theorem~2]{KS66} there is a normal conditional expectation \(E\) of \(eMe\) onto \(N\) with \(\varphi(x)=\varphi(E(exe))\) for all \(x\in M\) and all invariant positive normal functionals \(\varphi\). So \(\omega\mapsto\omega\circ E(e\,\cdot\,e)\) is an additive bijection of \(N_*^+\) onto the set of these functionals; its inverse is the restriction to \(N\). Let \(c(\omega)=\fh(\omega\circ E(e\,\cdot\,e))\). By part (a) the function \(c\) is additive and homogeneous.

It is lower semicontinuous. For let \(\gamma\colon M_d(\CC)\to M\) be a channel. By Lemma~\ref{l:continuous} (b) there is for every \(\eps>0\) a \(\delta>0\) with \(|H_\varphi(\gamma;F)-H_{\varphi'}(\gamma;F)|\le\eps|F|\) for all \(F\) and all invariant normal states with \(\|\varphi-\varphi'\|\le\delta\). So \(\varphi\mapsto h_\varphi(\gamma,\alpha)\) is continuous for the norm, and \(\fh\) is the supremum of these functions. Therefore \(c\) belongs to the extended positive part of \(N\). By \cite[Theorem~1.5]{Haa79} it has a spectral resolution in \(N\). For unitary \(v\in N\) we have \(c(\omega\circ\Ad v)=c(\omega)\) by Lemma~\ref{l:corner} (a), because \(\Ad(v+1-e)\) commutes with \(\alpha\). So the spectral projections of \(c\) are in the centre of \(N\), and \(c\) belongs to the extended positive part of the centre. We extend it by \(0\) to the centre of \(M^\alpha\). This proves (b). If \(M^\alpha\) is a factor, then \(c_\alpha\) is a number in \([0,\infty]\), and this is (c).\qed

By (b) the entropy is also additive for infinite sums of invariant functionals. For \(M=L^\infty(X,\mu)\) and \(G=\ZZ\) the operator \(c_\theta\) is an invariant function on \(X\), and its integral for an invariant probability measure \(\nu\) with a density with respect to \(\mu\) is the entropy of \(\nu\). By the theorem of Jacobs \(c_\theta(x)\) is, for almost all \(x\), the entropy of the ergodic component of \(x\).

\begin{example}\label{ex:operator}
Let \(\theta_1\) and \(\theta_2\) be Bernoulli shifts of the hyperfinite factor \(R\) of type \(\II_1\) in the sense of \cite[Theorem~4]{CS75} with the entropies \(s_1\ne s_2\). They are ergodic, and all their powers \(\ne\id\) are outer. By a theorem of Connes \cite[Corollary~3]{Con75} they are outer conjugate. So after a conjugation we can assume that \(\theta_2=\Ad v\circ\theta_1\) with a unitary element \(v\in R\). Let \(\theta\) be the automorphism of \(M_2(R)\cong R\) that applies \(\theta_1\) to every entry and then \(\Ad\operatorname{diag}(1,v)\). It is \(\theta_1\) on the first corner and \(\theta_2\) on the second corner. An element whose only entry \(\ne0\) is \(x\) at the place \((1,2)\) is fixed if and only if \(\theta_1(x)=xv\). Then \(\theta_1(xx^*)=xx^*\), and so \(xx^*\) is a number. If \(x\ne0\), we can assume that \(x\) is unitary, and then \(\Ad x\circ\theta_2=\Ad(xv)\circ\theta_1=\Ad\theta_1(x)\circ\theta_1=\theta_1\circ\Ad x\). This is impossible, because \(\theta_1\) and \(\theta_2\) have different entropy. So the fixed point algebra of \(\theta\) is \(\CC p+\CC(1-p)\), where \(p\) is the unit of the first corner, and \(c_\theta=s_1p+s_2(1-p)\). The invariant normal states are \(x\mapsto\lambda\tau(x_{11})+(1-\lambda)\tau(x_{22})\) with \(0\le\lambda\le1\), where \(\tau\) is the trace of \(R\), and they have the entropy \(\lambda s_1+(1-\lambda)s_2\).
\end{example}

\subsection{Nuclear \texorpdfstring{\(C^*\)}{C*}-algebras}

Let \(\alpha\) be an action of \(G\) on a nuclear \(C^*\)-algebra \(A\) with unit. Then \(A^{**}\) is injective \cite{CE77}, and \(\alpha\) extends to an action on \(A^{**}\). The states of \(A\) are the normal states of \(A^{**}\). If \(\varphi\) is an invariant state and \(z\) is its central support in \(A^{**}\), then \(z\) is fixed by \(\alpha\), and \(\pi_\varphi(A)''\cong A^{**}z\). So by Lemma~\ref{l:corner} the entropy \(h_\varphi(\alpha)\) is the entropy of the action on \(A^{**}\), and part (a) of Corollary~\ref{cor:B} follows from Theorem~\ref{thm:A}. For part (b) let \(\varphi=\lambda\varphi_1+(1-\lambda)\varphi_2\) be an equilibrium state for \(x\) with invariant states \(\varphi_1\) and \(\varphi_2\) and \(0<\lambda<1\). Then the finite supremum of \(h_\psi(\alpha)-\psi(x)\) is equal to \(\lambda(h_{\varphi_1}(\alpha)-\varphi_1(x))+(1-\lambda)(h_{\varphi_2}(\alpha)-\varphi_2(x))\), and so \(\varphi_1\) and \(\varphi_2\) attain it too. If we knew only that the entropy is concave, we could not draw this conclusion.\qed

\end{document}